%% file: paper.tex
\documentclass[a4paper,UKenglish,cleveref]{lipics-v2021}
\usepackage{booktabs,microtype,tikz,array}
\usetikzlibrary{arrows.meta,positioning,calc}
\input{data.tex}
\definecolor{ink}{HTML}{17436B}
\definecolor{sea}{HTML}{126654}
\definecolor{rust}{HTML}{984414}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\newcommand{\repo}{https://github.com/JUrban/hl-native-reflection}
\newcommand{\ev}[2]{\href{\repo/blob/\revision/#1}{#2}}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\newcommand{\pf}[2]{\ev{proof/#1.ml}{\code{#2}}}
\newcommand{\fly}[2]{\href{https://github.com/flyspeck/flyspeck/blob/1ce0353008eba83d3c76ae9a25c3c242e4802d53/#1}{#2}}
\newcommand{\port}[2]{\href{https://github.com/JUrban/flyspeck-candle-project/blob/bce068ce33343cd408a4947df4e43364b41bab0e/#1}{#2}}
\newcommand{\run}{\code{X86_RUN}}
\newcommand{\acc}{\mathsf{Accept}}
\newcommand{\Run}{\mathsf{Run}}
\newcommand{\Call}{\mathsf{Computes}}
\newcommand{\Cov}{\mathsf{Covered}}
\newcommand{\RIP}{\mathsf{RIP}}
\newcommand{\RSP}{\mathsf{RSP}}
\newcommand{\bn}{\mathsf{num}}
\newcommand{\sptr}{\mathit{sp}}
\newcommand{\ret}{\mathit{ret}}
\newcommand{\tabsetup}{\small\renewcommand{\arraystretch}{1.1}}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\tikzset{box/.style={draw=ink,fill=ink!4,rounded corners=1.5pt,line width=.6pt,
  font=\sffamily\small,align=center,inner sep=4pt},
  fact/.style={box,draw=sea,fill=sea!5},
  obs/.style={box,draw=rust,fill=rust!6},
  arr/.style={-{Stealth[length=2mm]},line width=.7pt,draw=ink},
  note/.style={font=\footnotesize\sffamily,align=center,inner sep=2pt}}
\title{Kepler in One Kernel: Verified Machine-Code Reflection in HOL Light}
\titlerunning{Kepler in One Kernel}
\author{Josef Urban}{AI4REASON, Czechia \and University of Gothenburg and Chalmers University of Technology, Gothenburg, Sweden}{}{}{}
\authorrunning{J. Urban}
\Copyright{Josef Urban}
\supplement{Proof scripts, native monitor, interpreter, measurements and session records}
\supplementdetails[subcategory={Source code and data}]{Software}{https://github.com/JUrban/hl-native-reflection}
\funding{This work was supported by the ERC Advanced Grant NextReason
(grant agreement 101200949) and by the sponsors of the AI4REASON institute
(\url{https://ai4reason.eu/funding}).}
\hideLIPIcs
\AtBeginDocument{\hypersetup{pdfsubject={Research draft on native reflection and Flyspeck}}}
\begin{document}
\maketitle

\begin{abstract}
Flyspeck's formal proof of the Kepler conjecture is a landmark of
interactive theorem proving, yet it was never one theorem of one prover.
Its final HOL Light theorem assumes a classification of tame plane graphs
that was proved in Isabelle/HOL, run as generated ML code and translated
into HOL Light by hand. Its nonlinear inequalities were proved in separate
HOL Light sessions and imported by matching MD5 digests. We close these
gaps with proof by reflection at the level of machine code. One new
HOL Light kernel rule observes a run of x86-64 code whose correctness
for all inputs is proved in HOL Light itself, with the s2n-bignum model of the processor,
and returns a theorem about the result. No compiler or evaluator is
trusted for the reflected programs. A verified \vmbytes-byte interpreter
and a proof-producing compiler let one machine proof carry two of
Flyspeck's large computations. In a single HOL Light process we prove
the 23,242 nonlinear cases in \nlhours{} hours with twelve concurrent
monitors, where the original verification took about 5,000 processor-hours.
We classify the tame graphs for Flyspeck's own constants in \graphwall{}
hours and check the 43,078 linear programs by ordinary inference
\lpgain{} times faster than before. Modus ponens with Flyspeck's main
statement gives $\vdash\mathtt{the\_kepler\_conjecture}$ with no hypotheses,
the three standard axioms and \allcalls{} logged native runs. The proof
was found in one incremental session. A fresh replay has so far reproduced
it up to the graph computations.
\end{abstract}

\section{Introduction}\label{sec:intro}

The Kepler conjecture says that no packing of congruent balls in three
dimensions is denser than the familiar stack of oranges. Hales's proof
combined hundreds of pages of geometry with very large computations.
The refereeing could not certify the computer parts completely, and the
Flyspeck project answered with a formal proof, completed in
2014~\cite{fly}. It remains one of the largest formal proofs ever built.
It is not, however, a single derivation. Its three computational parts
were checked in three different ways.
\begin{itemize}
\item The 43,078 linear programs were checked in the main HOL Light session.
\item The nonlinear inequalities were proved in many separate HOL Light
sessions, mostly in parallel on the Microsoft Azure cloud, in about 5,000
processor-hours. A modified HOL Light admitted their theorems into the
main session whenever a recorded MD5 digest matched~\cite[Sections 5--6]{fly}.
\item The classification of tame plane graphs was proved in
Isabelle/HOL~\cite{afp,tame}. Its enumeration ran as ML code generated
from the logic. The statement was translated into HOL Light by hand
and entered the main proof as an assumption.
\end{itemize}
In the notation of the
\fly{text_formalization/general/the_kepler_conjecture.hl}{final source file},
the main HOL Light theorem is therefore an implication.
{\small\setlength{\mathindent}{0pt}\[
  \vdash
  \underbrace{\mathtt{import\_tame\_classification}}_{G}
  \land
  \underbrace{\mathtt{the\_nonlinear\_inequalities}}_{N}
  \Rightarrow
  \underbrace{\mathtt{the\_kepler\_conjecture}}_{K}
\]}%
Hales et al.\ call the hand translation of $G$ their
``single greatest vulnerability to error''~\cite[Section 10]{fly}.

Why does this matter if every part was checked by some prover? Because
each seam lies outside every kernel. A theorem printed by another process
cannot be passed to modus ponens. A digest import trusts the files and
the environment of other sessions. A hand translation can change a
quantifier, or match two different notions of graph, tameness or
isomorphism in two logics. Generated code trusts the code generator.
The LCF approach~\cite{lcf,hol} gives a small and single point of trust
only if the whole argument passes through one kernel, with one set of
definitions.

The obstacle has always been cost. In HOL Light even numeral arithmetic
is derived from primitive inferences. Proof by reflection is the standard
remedy: prove an evaluator correct once, then run it. Candle, a verified
CakeML implementation of HOL Light~\cite{candle}, gained such an
evaluator~\cite{compute}, and the Flyspeck in Candle project~\cite{port}
used it to reprove both large computations. At the revision we build on,
those theorems are spread over separate Candle sessions, and the graph
theorems concern copies of Flyspeck's definitions.

\begin{table}[t]
\caption{Where Flyspeck's computations were checked and how long they took.
The Flyspeck figures are as reported for 2014 hardware~\cite{fly}. Ours were
measured on one shared 2017 Xeon Platinum 8173M host under varying load.
Summed times overlap and include contention. The columns compare complete
systems, not processors.}\label{tab:headline}
\centering\footnotesize\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}L{2.3cm}L{4.95cm}L{5.75cm}@{}}
\toprule
Part & Flyspeck & This paper, one extended HOL Light process\\
\midrule
Nonlinear, 23,242 cases
 & Separate HOL Light sessions; about 5,000 processor-hours on Azure;
   imported by MD5 digest
 & \nlhours\,h with twelve monitors. The ordinary cases sum to
   \nlsumhours\,h, against \candlehours\,h of Candle kernel time
   (\cref{sec:nl})\\
Tame graphs, 4 cases
 & Isabelle/HOL with generated ML; statement translated by hand
   and assumed
 & \graphwall\,h with up to 68 monitors, for Flyspeck's own constants
   and its linear programming archive (\cref{sec:graph,sec:join})\\
Linear programs, 43,078 leaves
 & Main HOL Light session; about 15\,h on a 2.4\,GHz computer
 & Same verifier and ordinary inference; \lphours\,h, against
   \lpcontrolhours\,h with the original arithmetic (\cref{sec:lp})\\
Final theorem
 & $\vdash G\land N\Rightarrow K$
 & $\vdash K$, no hypotheses, three standard axioms (\cref{th:kepler})\\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\node[obs,text width=8.95cm] (vm) at (-1.92,0)
  {\textbf{One verified x86 interpreter, observed by a trusted rule}\\
    5,735 calls for inequalities \qquad 15,990 calls for graphs};
\node[box,text width=4.05cm,minimum height=1.33cm] (nl) at (-4.32,-1.85)
  {\textbf{23,242 cases}\\812 prepared statements\\541 original inequalities};
\node[box,text width=4.05cm,minimum height=1.33cm] (gr) at (.48,-1.85)
  {\textbf{Four graph searches}\\Coverage up to isomorphism\\Equality of archive lists};
\node[box,text width=2.95cm,minimum height=1.33cm] (lp) at (4.72,-1.85)
  {\textbf{Linear programs}\\43,078 leaves\\Ordinary inference};
\node[box,text width=2.95cm] (geo) at (4.72,0)
  {\textbf{Flyspeck}\\Geometry};
\node[fact,text width=2.7cm] (n) at (-4.32,-3.49) {$\vdash N$};
\node[fact,text width=2.7cm] (g) at (.48,-3.49) {$\vdash G$};
\node[fact,text width=2.95cm] (main) at (4.72,-3.49) {$\vdash G \land N \Rightarrow K$};
\node[fact,text width=3.92cm] (conj) at (-1.92,-4.73) {$\vdash G \land N$};
\node[fact,text width=2.95cm] (k) at (4.72,-4.73) {\textbf{Kepler}\quad $\vdash K$};
\draw[arr] (vm.south -| nl) -- (nl);
\draw[arr] (vm.south -| gr) -- (gr);
\draw[arr] (nl) -- (n); \draw[arr] (gr) -- (g);
\draw[arr] (lp) -- (main);
\draw[arr] (geo.east) -- ++(.28,0) |- (main.east);
\draw[arr] (n) -- (conj); \draw[arr] (g) -- (conj);
\draw[arr] (conj) -- node[above,note]{modus ponens} (k);
\draw[arr] (main) -- (k);
\end{tikzpicture}
\caption{The proof constructed in one process. The graph and linear
program proofs meet at an archive of 19,715 graphs. Each arrow into the
final inference carries a theorem value. The orange box marks the use of
the additional rule.}
\label{fig:overview}
\end{figure}

\subparagraph*{Reflection down to the machine.}
We remove the seams by moving the evaluator down to the bytes the
processor executes (\cref{sec:rule}). HOL Light already hosts the
s2n-bignum framework~\cite{s2n}, in which x86-64 programs are proved
correct against a formal model of the instruction set. Such a theorem
speaks about exact program bytes and every input. We add one kernel
rule, \run, that combines such a theorem with an observed execution
of those bytes and returns the theorem about the result. No compiler
stands between the proved bytes and the executed ones. Beyond stock
HOL Light we trust a \runlines-line kernel extension, a \pinlines-line
bootstrap check, a \monitorlines-line monitor, Linux and the processor's
agreement with the model. The kernel logs every successful observation,
so a session can account for each external fact it used.

Native execution is not automatically fast. A monitor launch costs
milliseconds, and HOL Light's derived arithmetic wins on small numbers
(\cref{sec:cost}). The gains come from moving whole finite
arguments into one call. Rather than verify new machine code for every
checker, we verified one \vmbytes-byte interpreter for a stack language
over numbers and pairs (\cref{sec:vm}). A proof-producing compiler turns
HOL equations into its bytecode, so neither the compiler nor the checkers
need to be trusted. Flyspeck's interval checker (\cref{sec:nl}) and graph
enumeration (\cref{sec:graph}) both run on this interpreter. OCaml threads
let one HOL Light process drive dozens of monitors at once, while every
theorem remains a value in that process.

\subparagraph*{Results.}
In one HOL Light process we obtained $\vdash K$ with no hypotheses for
Flyspeck's original definition of the statement (\cref{fig:overview}).%
\footnote{Blue links point to sources and run records at the evidence
revision \href{\repo/tree/\revision}{\texttt{\pin}}. The
\ev{results/kepler-theorem.txt}{closing transcript} includes the expanded
statement and the axiom check.}
To our knowledge this is the first time the Kepler conjecture is a
theorem of a single proof assistant session. It is also much cheaper
(\cref{tab:headline}). The numerical part that took about 5,000
processor-hours in 2014 now takes \nlhours{} hours of elapsed time.
On the largest certificates our route needs less than half of
Candle's kernel time, and shared proofs cut the summed time for all
ordinary cases to a fifth. The graph classification, spread over about
106 single-core Candle session-hours~\cite{port}, completes in
\graphwall{} hours in one process. There it gains no time per core.
Its gain is that parallel work no longer forces the proof out of the kernel.

\subparagraph*{Contributions.}
\begin{itemize}
\item \emph{A kernel rule for verified machine code} (\cref{sec:rule}).
We state \run{} precisely and prove in stock HOL Light why the first
breakpoint stop satisfies a program's eventual postcondition. A digest
of the kernel state pins the meaning of the contract.
\item \emph{One machine proof for many checkers}
(\cref{sec:cost,sec:vm}). We measure where native execution pays and
verify an interpreter that, with proof-producing compilation, needs no
compiler correctness theorem and no new machine proof per application.
\item \emph{Parallel reflection inside one LCF kernel}
(\cref{sec:nl,sec:graph}). We batch and share proofs for the inequalities.
A coverage rule turns untrusted parallel plans for an exhaustive tree
search into sound theorems.
\item \emph{The Kepler conjecture in one HOL Light session}
(\cref{sec:lp,sec:join}). We join the three parts for Flyspeck's own
constants, prove that the graph classification and the linear programs
speak about the same archive, speed up the linear programs without new
trust, and audit all \allcalls{} native runs.
\end{itemize}
Nothing in the rule or the interpreter mentions Flyspeck. Other verified
s2n-bignum routines can be specialised to the interface of \run{}, as we
do for its multiplication. The price is an observational assumption that
stock HOL Light does not make (\cref{sec:trust}). Reproducing the
derivation requires the extension. We think an explicit, logged and
small assumption is a good exchange for the implicit seams it removes,
and \cref{sec:conclusion} discusses how it could be checked further.

\section{A kernel rule for verified machine code}\label{sec:rule}

Consider a routine that takes a nonzero integer and returns the index
of any set bit. Several answers are correct, and recomputing a canonical
one would be unnecessary. We therefore specify a relation
$R:\mathbb N\to\mathbb N\to\mathbb N\to\mathsf{bool}$ between two inputs
and an output. The \ev{proof/search.ml}{search} relation requires the
index of a set bit. A checker can instead return only a status code.
Both are instances of one interface.

\subsection{The theorem required at the call site}

Let $c$ be a literal list of bytes, $m,n,p$ counts of 64-bit limbs,
$k$ a stack allowance in bytes and $b$ a Boolean selecting status
checking. For a state $s$, write $[x]_m^s$ for the natural number
in $8m$ little-endian bytes at $x$. The HOL predicate
$\Call(c,m,n,p,k,b,R)$ abbreviates \pf{contract}{nc_computes}.
It requires $m,n,p<2^{64}$ and, for \emph{every} choice of
addresses, return address $\ret$ and input numbers $a,d$, the
s2n-bignum~\cite{s2n} judgement
$\mathsf{ensures}\ \mathsf{x86}\ \mathit{Pre}\ \mathit{Post}\ \mathit{Frame}$
whenever the memory layout is legal. The five disjoint regions are
the code, the two inputs, the output, and the stack from $\sptr-k$
through the eight-byte return slot at $\sptr$. The precondition
requires $c$ at the entry PC, the initial instruction and stack pointers,
$\ret$ in the return slot, System~V arguments $(p,z,m,x,n,y)$,
$[x]_m^s=a$ and $[y]_n^s=d$. The working stack need not be zeroed.
With $B_b(u)\equiv (b\Rightarrow\mathsf{RAX}(u)=0)$, the postcondition is
\[
 \RIP(u)=\ret \ \land\ \RSP(u)=\sptr+8\ \land\
 \bigl(B_b(u)\Rightarrow R\ a\ d\ [z]_p^u\bigr).
\]
The frame permits the stack pointer, the ABI's volatile registers
and flags, the output and the designated stack region to change.
For $b=\mathsf{false}$ the relation is obligatory whatever the return
register holds. For $b=\mathsf{true}$ a nonzero status gives the machine
an explicit refusal path.

The \ev{kernel/run.ml.inc}{new kernel operation} has the following
form, where overbars denote HOL numerals and the right premise is an
external observation.
\[
 \frac{\vdash\Call(c,m,n,p,k,b,R)
   \qquad \mathsf{observe}_{c,m,n,p,k,b}(a,d)=r}
      {\vdash R\ \overline a\ \overline d\ \overline r}
 \quad \textsc{X86\_Run}
\]
The caller supplies a theorem and two terms. The kernel checks the head
constant and arity, the empty hypothesis list, literal parameters,
closure of $R$ in term and type variables, and canonical numerals fitting
the buffers. It constructs the output numeral itself. Zero-length buffers
represent zero. Refusal, a fault or a timeout produces no theorem, so a
refusal is no evidence for $\neg R$.

\subsection{Why does the first stop suffice?}

An \emph{eventual} postcondition need only hold at some point in a run.
If a program can reach the return address, leave it and come back,
its first visit might carry the wrong answer, yet a monitor naturally
observes the first visit. We arrange that the return address points to
the byte \texttt{0xCC}, the one-byte \texttt{INT3} instruction. The
x86 decoder of the model has no case for that opcode. This difference
gives a convenient boundary between the model and the monitor.

Write $s\leadsto_D u$ for a finite sequence of model steps from $s$
to $u$ with no state \emph{before} $u$ satisfying $D$. The empty
sequence is allowed. The s2n-bignum predicate $\mathsf{eventually}(P,s)$
has two introduction cases. Either $P(s)$ holds, or $s$ has a
successor and every successor eventually satisfies $P$.

\begin{lemma}[First stop, \pf{observe}{NC_FIRST_STOP}]\label{lem:first}
If $s\leadsto_D u$, $\mathsf{eventually}(P,s)$,
$\forall v.\ P(v)\Rightarrow D(v)$, and $u$ has no successor,
then $P(u)$.
\end{lemma}
\begin{proof}
Induct on the path. For the empty path, the successor case is
impossible. For a first step $s\to t$, we have $\neg D(s)$, hence
$\neg P(s)$. The successor case gives $\mathsf{eventually}(P,t)$.
Apply the induction hypothesis to the remaining path.
\end{proof}

\begin{theorem}[Observation, \pf{bridge}{NC_OBSERVE_RUN}]\label{th:obs}
Assume the program theorem, a legal layout, a valid entry state $s$
with the byte encodings of inputs $a<2^{64m}$ and $d<2^{64n}$,
and $s\leadsto_D u$ for $D(v)\equiv\RIP(v)=\ret$.
If the byte at $\RIP(u)$ is \texttt{0xCC} and $B_b(u)$ holds, then
$R\ a\ d\ r$, where $r$ decodes the $8p$ output bytes at $z$ in $u$.
\end{theorem}
\begin{proof}
The decoder returns failure for every byte list beginning with
\texttt{0xCC}. Thus $u$ has no successor
(\pf{observe}{NC_TRAP_STUCK}). Apply \cref{lem:first} with
$P(v)=\mathit{Post}(v)\land\mathit{Frame}(s,v)$. The judgement
supplies eventuality and the postcondition implies $D$. Apply
$B_b(u)$ and the little-endian input and output lemmas.
\end{proof}

The proof works for a nondeterministic step relation. Replacing
\emph{every successor} by \emph{some successor} would invalidate the
induction. Stuckness forces the postcondition at the endpoint, so the
formal theorem need not assume $\RIP=\ret$ there, although the monitor
checks it too.

\subsection{What remains trusted?}\label{sec:trust}

The \ev{src/monitor.c}{Linux monitor} prepares private mappings with
guard pages, write-protects the code and inputs, and puts the breakpoint
on a separate executable page. It sets registers in a traced child after
the child has installed a system call filter that denies everything.
The parent checks the reported stop, the instruction and stack pointers
and any required status, then reads the agreed output. We interpret the
observation at the instant \emph{before} the breakpoint executes.

The parent supplies no HOL derivation of the path in \cref{th:obs}.
We trust that the actual entry, execution up to the trap and decoded
answer have such a model witness. This covers the extension's packing
and decoding, the monitor and its build, the loader, Linux, and the
processor's agreement with the model on the instructions used. The
\ev{results/forms.md}{instruction inventory} and
\ev{results/cosim.txt}{processor comparisons} test selected cases but
cannot prove this agreement. As for any HOL Light extension, we also
assume a trusted OCaml environment.

A second problem is logical. A weakened definition with the name
\code{nc_computes} could make a theorem of the required shape trivial.
The \ev{kernel/pin.ml.inc}{bootstrap} therefore hashes the kernel state
up to and including that definition: type arities, constants, equations,
type definitions and axioms in kernel order. Its expected digest is
reconstructed in a kernel with the primitive absent. Conservative
definitions may follow, but each call checks that the axiom list is
unchanged, and the switch defaults to off. An
\ev{scripts/test_altered.ml}{altered lookalike contract} is refused. The
\ev{TRUST.md}{trust assumptions} are thus explicit but stronger than those
of a stock HOL Light conversion. A compromised monitor could still echo
the request and invent a plausible answer, as an
\ev{scripts/test_transport.py}{isolated transport test} illustrates.

\section{When does a native call pay?}\label{sec:cost}

A monitor process per inference is expensive, so we first measured the
whole conversion. We specialised s2n-bignum's
\ev{proof/arithmetic.ml}{addition and multiplication theorems} to the
interface above. For addition, choosing $p>\max(m,n)$ makes truncation
irrelevant, since $a+d<2^{64p}$. An observation and beta reduction then
give an ordinary equation. We also verified copying, summing bytes,
finding a set bit and subtractive Euclid, which exercise both modes of
the status flag.

\begin{table}[t]
\caption{\ev{results/a1.csv}{Median time in milliseconds} to prove one
equation on two dense inputs. The derived columns use HOL Light's
\code{NUM_ADD_CONV} and \code{NUM_MULT_CONV}. Timeout means the
first attempt reached the 30\,s limit.}\label{tab:arith}
\centering\tabsetup
\begin{tabular*}{.94\linewidth}{@{\extracolsep{\fill}}rrrrr@{}}
\toprule
& \multicolumn{2}{c}{Addition} & \multicolumn{2}{c}{Multiplication}\\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}
Bits per input & Derived & Native & Derived & Native\\
\midrule\arithrows
\bottomrule
\end{tabular*}
\end{table}

The \ev{scripts/bench.ml}{arithmetic experiment} took three trials per
cell on one pinned logical CPU of the shared host, each in a fresh fork.
The clock covers specialisation, packing, monitor verification and launch,
and building the result term. Each conclusion was checked against Zarith
afterwards. At 1,024 bits addition is still cheaper by ordinary inference,
but multiplication has crossed over. At 16,384 bits the native rule is
about 730 times faster, and at a million bits it takes about a second
where the derived conversion times out (\cref{tab:arith}). A native call
for every small arithmetic step would be a poor proof strategy.

\subsection{A reflected proof over a real interval}

A better unit of computation is the entire finite part of an argument.
Take $0\le x\le1$ and prove $x(1-x)<2501/10000$. Completing the square
would be simpler, but subdivision lets three evaluators prove exactly
the same numerical lemma. Split the unit interval into $k$ pieces and
put $S=2k$. On piece $i$, the scaled factors $Sx$ and $S(1-x)$ lie within
one of $m_i=2i+1$ and $S-m_i$, respectively. Both factors are nonnegative, so
\[
  S^2 x(1-x)\le(m_i+1)(S-m_i+1)
     =m_i(S-m_i)+S+1.
\]
Let $M(k)$ be the maximum of these bounds for $0\le i<k$.
The \pf{mini}{NC_MR_SOUND} proof covers the endpoints as well as the
interiors. A \ev{proof/mini_machine.ml}{verified 72-byte loop} computes
the maximum, refusing inputs outside $1\le k\le 2^{30}$. For $k=8192$
it yields $M(k)=67\,125\,248$. The remaining comparison
$10\,000 M(k)<2501 S^2$ and the real inference use ordinary HOL.

\begin{table}[tb]
\caption{Median milliseconds to prove the numerical maximum, over five
trials. The grid sizes link to the raw times. The final inference about
real numbers is outside the measurement.}\label{tab:grid}
\centering\tabsetup
\begin{tabular*}{.94\linewidth}{@{\extracolsep{\fill}}rrrr@{}}
\toprule
Pieces & Stock HOL Light & HOL Light with \run & Candle\\
\midrule\boxrows
\bottomrule
\end{tabular*}
\end{table}

The \ev{scripts/mini.py}{grid experiment} used separate warm sessions,
one pinned CPU per grid size, timed by an external clock reading markers
from the output pipes. Candle~\cite{candle,compute} used its own
\ev{candle/mini.ml}{reflected computation} in our
\ev{scripts/candle.sh}{local build}. At 8,192 pieces the native call is
about 1,360 times faster than stock HOL Light. Candle is faster still at
this size, where pipe latency and scheduling dominate. When the grid grows
32-fold, the native time barely changes while Candle's grows about 26-fold
(\cref{tab:grid}). The loop is specialised to one polynomial, however,
and Flyspeck needs an evaluator for a much wider language.

\section{One machine proof for two checkers}\label{sec:vm}

We separate three programs. The first is a fixed x86-64 interpreter.
The second is a bytecode program compiled from equations in HOL.
The third, in the nonlinear application, is the expression to be bounded,
represented as data for a checker written in those equations.
Confusing the second with the third would lose the connection to the
original mathematical expression.

\subsection{Prove exactly what a caller needs}

A value is either a natural number or an ordered pair of values,
as in Candle's computation language~\cite{compute}. An instruction
is one 64-bit limb with four byte fields and a 32-bit immediate.
It selects an operation, two offsets into the old value stack, and a
pop count. Instructions include projections and pairing, natural
arithmetic, tests and control transfers. We define $\Run(P,f,i,S)$ by
primitive recursion on the instruction count $f$, with bytecode numeral
$P$, instruction index $i$ and stack $S$. At zero fuel it is false.
At positive fuel a halt tests whether the selected value is the number
one. Other instructions continue with one less unit of fuel. In HOL,
\[
  \acc(P)\ \equiv\ \exists t\,f.\ \Run(P,f,0,[t]).
\]
Here $t$ is an arbitrary value. The \pf{vm_start}{nc_accept} definition
uses \pf{vm_image}{nc_fetch} to decode the limbs of $P$.

\begin{theorem}[Interpreter, \pf{vm_machine}{NC_VM_MACHINE}]\label{th:vm}
For the \ev{proof/vm_code.ml}{literal \vmbytes{} bytes} $I$ and all
$m,n<2^{64}$,
\[
 \vdash \Call(I,m,n,0,2^{26},\mathsf{true},
          \lambda P\,w\,r.\ \acc(P)).
\]
\end{theorem}

The second input $w$ supplies the physical token stream. The relation
forgets $w$ and the empty output $r$. This deliberate weakening is useful.
Suppose we can prove that \emph{any} successful witness for the fixed
program $P$ suffices for a goal $Q$. An observation yields precisely the
existence we need. A corrupted witness can cause refusal or supply another
valid proof. The statement, bounds, hypotheses of the checker and required
archive, in contrast, must be tied to $P$ by proof. Moving one of them into
the unconstrained witness would require proving the implication for every
possible replacement.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\node[fact,text width=5.8cm] (i) at (-3.35,0)
 {\textbf{Once in stock HOL Light}\\Machine theorem for interpreter $I$};
\node[box,text width=5.8cm] (s) at (3.35,0)
 {\textbf{For the particular goal $Q$}\\Checker soundness for all witnesses $t$};
\node[obs,text width=5.8cm] (o) at (-3.35,-1.7)
 {\textbf{Trusted observation}\\Run $I$ on $P,w$ and check zero status};
\node[box,text width=5.8cm] (c) at (3.35,-1.7)
 {\textbf{Proof-producing compilation}\\Justify the instructions of $P$ in HOL};
\node[fact,text width=5.8cm] (a) at (-3.35,-3.18) {$\vdash\acc(P)$};
\node[fact,text width=5.8cm] (b) at (3.35,-3.18) {$\vdash\acc(P)\Rightarrow Q$};
\node[fact,text width=2.2cm] (q) at (0,-4.32) {$\vdash Q$};
\draw[arr] (i)--(o); \draw[arr] (s)--(c);
\draw[arr] (o)--(a); \draw[arr] (c)--(b);
\draw[arr] (a)--(q); \draw[arr] (b)--(q);
\end{tikzpicture}
\caption{One use of reflection. The numeral $P$ must match in the two
premises of modus ponens. The right branch never needs to know which
witness the left branch used.}\label{fig:rule}
\end{figure}

\subsection{Inside the machine proof}

The \ev{src/vm.S}{interpreter} divides its 64\,MiB stack allowance between
a value stack and a pair arena. A number uses two limbs. An all-ones high
limb tags the low limb as the offset of a 32-byte pair. The
\pf{vm_heap}{nc_repr} predicate relates limbs to an abstract value below
an arena frontier $h$. For a pair at offset $q$ it requires $q+32\le h$
and represents each child below $q$, which excludes cycles but permits
sharing. Each stack slot also saves the frontier at which it was pushed.
When a function returns a number above an older stack suffix, the
\pf{vm_storage}{NC_REWIND} lemma lets the interpreter reclaim everything
allocated since. A returned pair might point into that area, a distinction
that later shapes the graph traversal.

The \pf{vm_loop}{NC_VM_LOOP} proof inducts on remaining fuel. At each
iteration the concrete state represents an abstract stack and program
counter, and an accepting abstract continuation suffices. The proof
follows fetch, selection, dispatch and the effect on storage. An
unsupported operand, overflow, invalid offset or exhausted resource can
lead only to rejection. The \ev{proof/vm_long.ml}{division proof}, for
example, verifies a shift and subtract loop on two limbs. With the
prologue and epilogue this gives \cref{th:vm} for arbitrary input,
including malformed bytecode. A \ev{FLYSPECK.md}{fresh stock HOL Light run}
proved it in 5\,min 39\,s on our host. A reader measured 6\,min 18\,s on a
separate two-core machine.

\subsection{From equations to an implication about a numeral}

The \ev{proof/vm_compile.ml}{compiler} is an ML program producing a
theorem for each compilation. Its central device is a backwards
implication about successful runs. Suppressing $P$, a block summary is
\[
  (i,S)\ \sqsupseteq_b\ (j,T)
   \quad\equiv\quad
  \forall f\le b.\ \Run(P,f,i,S)\Rightarrow\Run(P,f,j,T).
\]
In a typical expression block, $T$ holds the mathematical value of the
expression above the retained stack. The bound is the same on both
sides because acceptance is monotone in fuel. Summaries compose by
transitivity. For a recursive equation the compiler proves the function
summary by induction on $b$. The entry instruction consumes fuel, so
recursive calls in the body can use the induction hypothesis, and the
function's HOL equation identifies the value at return.

The \ev{proof/vm_direct.ml}{operand selector}, for example, can emit a
single addition reading two variables in place. The proof must show that
the selected offsets denote those variables and that the pop leaves
exactly the required suffix, so a bad offset prevents the block proof.
The \ev{proof/vm_pack.ml}{linker} discharges the assumed instruction
fetches by splitting the program numeral into a low limb and a shared
symbolic suffix, which avoids dividing a large numeral afresh at every
instruction. The jump to the entry point and the final halt give,
for a checker $C$,
\[
 \vdash \forall f\,t.\ \Run(P,f,0,[t])\Rightarrow C(t)=\bn(1).
\]
A proof that $C(t)=\bn(1)$ implies $Q$ then gives the right premise of
\cref{fig:rule}. No compiler correctness assumption is needed. The cost
is a fresh proof for each distinct application, which makes sharing
these proofs important.

\section{The nonlinear inequalities in one session}\label{sec:nl}

For a box $B\subseteq\mathbb R^6$, a typical obligation has the form
\[
  \forall x\in B.\quad
       f_1(x)<0\ \lor\ \cdots\ \lor\ f_j(x)<0.
\]
No single $f_i$ need work throughout $B$. A certificate is a tree.
An internal node splits the current box along a coordinate. A leaf
chooses a disjunct and asks the checker to prove strict negativity on
the whole sub-box. The untrusted search can try many subdivisions and
disjuncts. The proof must also establish coverage, since checking an
arbitrary list of good boxes would say nothing about a missing one.

\subsection{Soundness of the numerical test}

We use the \port{nl-fleet-v4/reports/REPORT.md}{version 4 checker and
certificates} of Flyspeck in Candle~\cite{port}, building on interval and
Taylor methods in Flyspeck~\cite{nl}, and replay the checker definitions
and soundness proofs in HOL Light. An interval is a signed midpoint and
a radius. For example, $((p,n),r)$ with scale $s=2^{40}$ encloses
$[(p-n-r)/s,(p-n+r)/s]$. Products must account for both radii and for
rounding when rescaling. With midpoint numerators $a,b$ and radii $u,v$,
a sufficient error numerator at scale $s^2$ is $|a|v+|b|u+uv$, plus the
rounding of the product midpoint. Underestimating either error could
turn a failed strict comparison into a false proof.

The checker propagates enclosures of the expression and its derivatives,
including second derivative bounds for the Taylor remainder. The
\port{nl-fleet-v4/src/v4d.ml}{certificate theorem} \code{NL_CERT_SOUND_V4}
lifts the test to the tree. The checker consumes tokens from a stream,
maintaining a stack of pending cells. A split replaces one cell by two,
a checked leaf removes one, and leftover tokens or cells both fail. The
induction establishes that acceptance implies the disjunction on every
cell originally on the stack, provided the expression programs are well
formed.

For each ordinary case the \ev{proof/nl_statement.ml}{source proof}
establishes well-formedness, identifies the functions computed by the
expression programs and shows that the rounded cell covers the source
domain. For example, in case zero of \code{prep-8631418063} the function
is the negative of Flyspeck's $\mathtt{delta\_x4}$, and a
\ev{results/nl-family-clean.json}{one-leaf certificate} suffices. The
\ev{proof/nl_link.ml}{link proof} turns interpreter acceptance into the
required sign on the source box. An empty stream, a trailing leaf, a wrong
disjunct and an unfinished split were all refused in this test.

Real inputs exposed a limitation of the bytecode arithmetic. In
\code{prep-7796879304} a denominator in a fixed-point reciprocal can
exceed a limb. We proved an \ev{proof/vm_divrem.ml}{alternative equation}
that doubles the divisor until it exceeds the numerator, then reconstructs
quotient and remainder on the way back. The \ev{proof/nl_wide.ml}{resulting
bytecode} runs on the same interpreter. Because the machine proof only
needs successful runs, such improvements never reopen it.

\subsection{Batching calls and sharing proofs}

The \ev{results/nl-inventory.json}{ordinary corpus} has 23,182 records
and \leafcount{} leaves. Two costs matter. Packing a program numeral and
launching a monitor cost time at each call. Proving that an expression
denotes the requested real function costs time even if its numerical
check is trivial. The \ev{proof/nl_series.ml}{series checker} takes a
common expression program $E$ and a list of jobs $(n_i,B_i)$, where
$n_i$ tokens belong to the cell $B_i$. With $\mathsf{OK}$ denoting return
of the number one, its splitting lemma is
\[
\begin{aligned}
 &\exists t.\ \mathsf{OK}(\mathsf{series}(t,E,(n,B)::L))\\
 &\quad\Longrightarrow
  (\exists u.\ \mathsf{OK}(\mathsf{cert}(u,B,E)))\ \land\
  (\exists v.\ \mathsf{OK}(\mathsf{series}(v,E,L))).
\end{aligned}
\]
Taking and dropping $n$ tokens supplies the two witnesses, so no
uniqueness of a parse or of a subdivision is needed. We also prove the
expression theorem once, with the twelve endpoints of a six-dimensional
box left as \ev{proof/nl_bounds.ml}{parameters}. Each use proves only
inclusion of its particular box. On the 1,234 records with at most
50 leaves, grouping by expression program cut the elapsed time from
\ev{results/nl-join-small.json}{\smallbefore{}} to
\ev{results/nl-series-small.json}{\smallafter{}} seconds. Most of the
saving was in proof preparation rather than in native calls.

The \ev{results/nl-series-v4.json.gz}{joint run} proved the 23,182
ordinary cases in \nlordwall{} seconds of elapsed time, with 5,713
observations on up to twelve concurrent monitors. The observations summed
to \nlobs{} seconds over the workers and the source and link proofs to
\nlparent{} seconds in the parent, \nlsumhours{} hours together, including
contention on a loaded host. The Candle port's
\ev{results/nl-summary.json}{recorded kernel times} for the same records,
from a machine of the same type, sum to \candlehours{} hours, and the
Flyspeck verification of 2014 took about 5,000 processor-hours~\cite{fly}.
Native code is faster on the largest trees. In earlier individual runs,
the \bigcount{} records with more than 1,150 leaves took \bigours{} seconds
including proof preparation, against \bigcandle{} seconds in Candle.
Shared expression proofs remove most of the remaining per-record cost. The
\ev{results/nl-series-extras.tsv}{remaining 60 cases} needed different
arguments. Five sharp inequalities can attain equality at a corner, so we
checked derivative signs, proved corner values in HOL and checked extra
sub-boxes. Four cases used inverse trigonometric rewrites with separate
side conditions. These nine used 22 observations. Solovyev's source
verifier handled the remaining 51 with the switch off. Through the
initial conjunction, all 23,242 cases took
\ev{results/nl-series-all.log.gz}{\nltime{} seconds}, excluding library
loading, compilation of the common program and reconstruction. A
\ev{FLYSPECK.md}{fresh fleet replay} with 28 workers also passed every
record, in 3\,h\,39\,min including loading and program proofs.

\subsection{Recovering Flyspeck's own theorem}

The conjunction is universally quantified over six real variables and
can be specialised more than once, so different conjuncts can be used
at different points. The \ev{proof/nl_reassemble.ml}{reconstruction}
specialises and splits the theorem, reorders the proofs by source and
index, and invokes Flyspeck's case proofs for 812 prepared statements.
At each requested leaf we check the conclusion and absence of hypotheses,
then discharge the leaf by \code{PROVE_HYP}. Substituting $\vdash\top$
for the first leaf of the example above was
\ev{results/nl-reassembled.txt}{rejected}. The approach follows the
\port{nl-fleet-v4/onesess/ks_step3.ml}{Candle reconstruction}. Flyspeck's
\fly{text_formalization/nonlinear/mk_all_ineq.hl}{original implications}
then recover 541 inequalities, and its
\ev{proof/nl_conclusion.ml}{merge proofs} give the six groups defining
$N$. At this point the process has $\vdash N$ and a history of 5,735
observations. No digest is consulted.

\section{Classifying tame graphs in parallel, inside one kernel}\label{sec:graph}

The combinatorial problem is to rule out a missing tame plane graph.
For a list $A$ of face lists, write $G_A(g)$ for
$\exists y\in A.\ \mathsf{iso\_fgraph}(\mathsf{fgraph}(g),y)$.
With the generator parameter $p$ fixed, write $g\to_p h$ when
$h$ is a child in Flyspeck's \code{next_plane} construction. The
key predicate in the \port{tame-candle/REPORT.md}{Candle development} is
\[
 \Cov_A(g)\ \equiv\
 \forall h.\ g\to_p^* h\ \land\ \mathsf{finalGraph}(h)\
       \land\ \mathsf{tame}(h)\ \Longrightarrow\ G_A(h).
\]
It is monotone under enlarging $A$. It requires neither that every
archive entry be tame nor that representatives be unique.

\subsection{From one step to a subtree}

The cases $p=0,1,2,3$ have largest face of size three through six.
Larger seeds already contain a final face too large for tameness.
The upstream monotonicity arguments justify pruning: a final face
persists in descendants and the number of vertices cannot decrease,
so a local bound that excludes every final tame descendant establishes
coverage vacuously. Some pruning steps depend on a table of canonical
face subdivisions. We keep its property \pf{tame_tabcheck}{tabprop 18}
as a premise and discharge it once by a separate program.

At a final graph a proposed archive index and vertex map can come from
an untrusted search. Under Flyspeck's own definitions we proved
\[
 \vdash\ \forall f_1\,f_2\,\phi.\quad
 \mathsf{x\_isotest}(f_1,f_2,\phi)\Rightarrow
 \mathsf{iso\_fgraph}(f_1,f_2).
\]
The \ev{results/kepler-theorem.txt}{lookup lemma} also proves membership
in the archive. For a branching step, the ported \code{STEP7_INV}
implies that if the step succeeds and all the resulting work is covered,
the original node is covered. Our \ev{proof/tame_walk.ml}{recursive
traversal} applies this implication first to the children, then to the
remaining siblings. It returns a number carrying a cursor into the
isomorphism hints, and an incorrect cursor still has to pass the test.
Returning a number lets the interpreter reclaim temporary pairs.

\subsection{Checking cuts chosen outside the logic}

A C enumerator gives the \ev{scripts/tame_plan.py}{planner} a stream
of child counts. The planner proposes paths, groups of adjacent subtrees,
local archives and hints. Trusting its count at even one node could
lose a child. We use a suffix convention that makes an underestimated
count harmless. Let $C(i,n)$ mean coverage of a group starting at
index $i$ in the actual list of children, with positive width $n$.
Define $C(i,0)$ to mean coverage of \emph{all} children from $i$ on.
The \pf{tame_join}{NC_PART_JOIN} rule is
\[
 \frac{n\ne 0 \qquad C(i,n)\qquad C(i+n,0)}{C(i,0)} .
\]
It follows from splitting a list into its first $n$ elements and
the suffix after dropping $n$. The final job always takes a suffix.
For example, given six children but a prediction of four, a split at
two leaves children two through five to the suffix job.
A predicted end is never a proof of end of list.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1.38cm,y=1cm]
\foreach \i in {0,...,5}{
  \node[box,minimum width=1.14cm,minimum height=.56cm] (c\i) at (\i,0) {$g_{\i}$};
}
\draw[draw=ink,line width=.9pt] (-.42,.48) --(-.42,.63)-- (3.42,.63)--(3.42,.48);
\node[note,above] at (1.5,.65) {Planner predicted four children};
\draw[draw=sea,line width=.9pt] (-.42,-.45)--(-.42,-.6)--(1.42,-.6)--(1.42,-.45);
\draw[draw=sea,line width=.9pt] (1.58,-.45)--(1.58,-.6)--(5.42,-.6)--(5.42,-.45);
\node[note,below] at (.5,-.63) {Prove $C(0,2)$};
\node[note,below] at (3.5,-.63) {Prove $C(2,0)$ on the actual suffix};
\end{tikzpicture}
\caption{An illustrative split. The proof of $C(0,0)$ includes both
unpredicted children. A wrong prediction can make the last job too
expensive, in which case there is no coverage theorem.}\label{fig:split}
\end{figure}

Each job computes its starting state from the seed and the proposed
path. A separate one-step check at each split uses an empty archive,
which prevents an unaccounted isomorphism claim there. We prove that each
local archive is included in the common archive, use monotonicity, combine
the groups from right to left (\cref{fig:split}) and lift coverage back to
the parent. The \ev{proof/tame_rejoin.ml}{join} uses only theorems returned
to the parent process, so a missing branch cannot be supplied by a job
identifier or a successful process exit.

For the larger cases the \ev{proof/tame_forest.ml}{traversal} releases
storage between siblings. Even reaching the root of a job can be costly,
because a deep path retains intermediate lists. A second strategy accepts
a proposed sequence of intermediate stacks, recomputes each edge and
compares the result with the next proposed stack. The comparison returns
a number, so its temporary pairs can be discarded before the next edge.
An induction on the path (\pf{tame_path}{NC_REACH_CORRECT}) recovers the
original starting stack. A \ev{TAME.md}{negative test} with a false
intermediate stack failed without changing the history.

\begin{table}[tb]
\caption{\ev{results/kepler-session.json}{Graph checks in the Kepler
session}. The job count includes each successful proof once. Each refusal
was retried successfully. Elapsed seconds include building jobs and joining
the case. The last column sums overlapping successful call times.}
\label{tab:graph}
\centering\tabsetup
\begin{tabular*}{.98\linewidth}{@{\extracolsep{\fill}}rrrrr@{}}
\toprule
Largest face & Jobs & Refusals & Elapsed (s) & Sum of calls (s)\\
\midrule\graphrows
\bottomrule
\end{tabular*}
\end{table}

In the joint session, 92 hexagon jobs needed the second method
(\cref{tab:graph}). Every refusal yielded no theorem. With up to 68
concurrent monitors, the four cases took \graphwall{} hours of elapsed
time. The table check took a further 10.95\,s and one observation,
bringing the graph total to 15,990. For comparison, the Candle port
proved the same cases in about 106 single-core session-hours, with
the pentagon case split across separate sessions joined outside any one
kernel~\cite{port}. Our successful calls sum to about \graphhours{} hours
of overlapping wall time, including waiting and contention, so we claim
no gain per core. The gain is structural. Parallel parts return theorems
to one parent, and $\vdash G$ is about Flyspeck's own constants.

\section{Linear programs: faster, with no new trust}\label{sec:lp}

Linear programming looks like another candidate for reflection. From
inequalities $a_i\cdot x\le b_i$ and nonnegative weights $\lambda_i$,
it is enough in the simplest case to check $\sum_i\lambda_i a_i=0$ and
$\sum_i\lambda_i b_i<0$. Flyspeck's
\fly{formal_lp/hypermap/main/prove_flyspeck_lp.hl}{verifier} does much
more. It starts from a hypermap and a tree of case splits, derives rows
in the context of each branch, proves the contradictions and establishes
that the splits cover the possibilities. A fast dot product would still
need a proof connecting its input to these row theorems.

We therefore kept this verifier and changed how it builds proofs. The
\ev{results/lp.tsv}{input inventory} contains \weights{} weights in
43,078 leaves. Many coefficient products recur. A
\ev{proof/kepler_products.ml}{cache} of $2^{20}$ slots retains closed
multiplication theorems. A hit requires equality with the full
left-hand term, including types and the operator. On a miss we use
the original conversion. The joint run recorded 102,225,682 hits and
10,430,736 misses. Adding sparse rows with a left fold can repeatedly
traverse a long partial sum, so we sort each group by leading variable,
add neighbours pairwise and repeat until one theorem remains, with
Flyspeck's \code{add_step'} proving each addition. On two
\ev{results/kepler-lp-trial.txt}{trial files} we checked identical
conclusions and hypotheses across alternating passes. Pairing had the
larger effect.

\begin{table}[tb]
\caption{Wall seconds summed across the 39 linear programming files.
The verifier derives the rows and then does the remaining terminal work,
including the sums. File time includes the verifier. Run names link to
the transcripts.}
\label{tab:lp}
\centering\tabsetup
\begin{tabular*}{.99\linewidth}{@{\extracolsep{\fill}}lrrrrr@{}}
\toprule
Run & Rows & Sums & Terminal work & Verifier & Files\\
\midrule\lprows
\bottomrule
\end{tabular*}
\end{table}

\Cref{tab:lp} compares the joint session, a second process with the
same optimisations, and a fresh control with original arithmetic, all
on the same shared host. The joint session needed \lphours{} hours
against \lpcontrolhours{} hours for the control, a factor of \lpgain.
Flyspeck reported about 15 hours on 2014 hardware~\cite{fly}. File time
includes reading certificates and garbage collection, and excludes
archive construction, inequality initialisation and final assembly.
Even eliminating the entire timed summation would save under two hours,
which left little incentive to bring another numerical language into the
first combined proof. The \ev{proof/kepler_lp.ml}{driver} checks that the
39 files cover all 19,715 archive identifiers exactly once. Flyspeck's
proof of the list predicate \code{ALL} then supplies
$\vdash\mathtt{linear\_programming\_results}$. The native switch was off
throughout this stage.

\section{One process, one theorem}\label{sec:join}

\subsection{One kernel and one set of definitions}

We first checked the nonlinear records in forked processes. This was
useful for testing coverage, but each child had a private theorem store.
For the joint proof, one parent prepares all applications and combines
the returned theorems. The \ev{proof/vm_parallel.ml}{workers} are OCaml
threads in the same process, and only the calls to \run{} are delegated.
OCaml 4.14 releases its runtime lock while waiting for I/O, so external
monitors run in parallel. The main thread restores logical order and
checks the change in the audit count. No operation converts a worker log
into a theorem.

After obtaining $N$ we continued the same session through Flyspeck's
linear programs and geometry, then ran the graph cases. Combining the
libraries required more than concatenating their load lists. The
\ev{scripts/kepler.py}{source adapter} and \ev{KEPLER.md}{change inventory}
record the changes. Some parser settings had to be local, such as
the x86 library's \code{top}, and two predicates named \code{eventually}
needed distinct names. Duplicate definitions such as \code{list_sum},
\code{sumn}, \code{flatten} and \code{cat} were reconciled by proving the
other library's defining equations for the existing constants. Most
importantly, an earlier \ev{results/tame-theorem.txt}{standalone
classification} used the Candle port's copies of the graph definitions.
The joint run \ev{proof/kepler_graph.ml}{loaded the actual Flyspeck modules}
and replayed the enumeration and isomorphism proofs on their constants.
A theorem about lookalike definitions would leave the implication open.

The most important identification was the archive. Proving that every
listed graph meets the requirements of the linear program verifier says
nothing about a missing tame graph, and exhaustiveness of one list says
little about a calculation on another. We needed both facts about the
same object. The graph proof concatenates its four local archives, while
Flyspeck's linear program development uses a different numeral syntax
for the vertices. We \ev{proof/kepler_archive.ml}{prove each distinct
numeral equality} and lift these equalities through the nested list
constructors by congruence, preserving order:
\[
 \vdash\ \mathtt{tame\_archive\_lists}=\mathtt{nc\_flyspeck\_archive}.
\]
Rewriting membership in the set of a list to list membership converts
the classification to precisely $G$. This step replaces the hand
translation of the original proof.

\subsection{The closing inferences}

Flyspeck's \fly{text_formalization/general/the_kepler_conjecture.hl}{last
proof} already uses the linear programming theorem to eliminate that
premise. We check the resulting implication against the expected term.
The \ev{proof/kepler_final.ml}{last steps} are short enough to give here,
with shorter ML variable names.
\begin{lstlisting}[columns=fullflexible,keepspaces=true,basicstyle=\ttfamily\small,xleftmargin=1em]
let kepler = MP main (CONJ graphs nonlinear);;
let bound = EQ_MP The_main_statement.the_kepler_conjecture_def kepler;;
\end{lstlisting}
We also compare the expanded result up to alpha-equivalence with a
separately written \ev{proof/kepler_import.ml}{formula}. The
\ev{proof/kepler_close.ml}{closing script} checks for empty hypotheses
and no free term variables on the three component theorems, the named
theorem and its expansion. The loaded
\fly{text_formalization/general/the_main_statement.hl}{definition of $K$}
is Flyspeck's original one.

\begin{theorem}[Kepler, in HOL Light extended with \run]\label{th:kepler}
For every packing $V\subseteq\mathbb R^3$ of centres of unit balls,
there is a real constant $c$ such that for every real $r\ge1$,
\[
   \left|V\cap\mathsf{ball}(0,r)\right|
     \ \le\ \frac{\pi r^3}{\sqrt{18}}+c r^2 .
\]
\end{theorem}

The centre separation is at least two. The constant may depend on the
packing, but one constant works for every radius, and dividing by $r^3$
makes the boundary term vanish. This quantifier order matters when
identifying the theorem. The equality check of its expansion is relative
to the loaded meanings of \code{packing}, \code{ball} and the other
constants.

\subsection{What does the audit establish?}

The kernel keeps the program theorem and the exact input and output bytes
of every successful observation. The \ev{proof/kepler_audit.ml}{exporter}
checks that every logged theorem is the expected instance of the same
closed interpreter contract, with the correct input lengths, empty output
and status checking enabled. It requires the nonlinear history to be the
original prefix of the complete history. For each group in
\cref{tab:audit} we hash the two lengths and buffers per call, sort the
fixed-length digests and hash their concatenation, which ignores scheduling
order and preserves repetitions. The log is process-wide and gives no
minimal dependency set for \cref{th:kepler}. The standard
\code{check_axioms()} test passed with infinity, choice and extensionality.
\ev{kernel/run.ml.inc}{\code{x86_log()}} returns the packed history.

\begin{table}[tb]
\caption{The \ev{results/kepler-audit.json}{session audit}. The third column
counts distinct pairs of input buffers. Graph programs include their local
data in the program itself. Every call had an empty output buffer.}
\label{tab:audit}
\centering\tabsetup
\begin{tabular*}{.99\linewidth}{@{\extracolsep{\fill}}lrrrr@{}}
\toprule
Phase & Successes & Distinct & Program bytes & Token bytes\\
\midrule\auditrows
\bottomrule
\end{tabular*}
\end{table}

The successful proof was incremental. We kept the process alive,
repaired failed scripts and continued with the theorem values already
obtained. Repeating the closing steps reproduced the same audit byte
for byte. A \ev{results/kepler-replay.txt}{second fresh process} on the
same host reproduced $N$ and the
\ev{results/kepler-replay-audit.json}{same multiset of nonlinear inputs},
verified the linear programs, loaded the geometry and graph setup and
reached $\vdash G\Rightarrow K$. It stopped before the graph computations.
A separate \ev{results/kepler-reduction.txt}{fresh reduction test} with
no observations left all four graph cases and both arithmetic premises
explicit. Neither test is a complete unattended replay, and development
pauses make the lifetime of the first process unsuitable as a timing for
the whole proof. The three timed stages above add up to about 16 hours,
excluding library loading.

\section{Related work}\label{sec:related}

\subparagraph*{Verified provers and verified evaluation.}
Davis and Myreen combined a soundness proof for Milawa's kernel with
the x86 verification of its Lisp runtime, Jitawa~\cite{milawa}. Candle
is a verified CakeML implementation of HOL Light~\cite{candle}.
Abrahamsson and Myreen proved that its fast evaluator returns theorems
derivable by the inference rules of HOL~\cite{compute}, and the approach
was adopted in HOL4~\cite{holitp}. These systems verify the prover or
its evaluator. We verify the program that the prover calls, at the level
of its bytes, and keep the observation rule and monitor trusted. This
admits both the specialised loop of \cref{sec:cost} and the general
interpreter of \cref{sec:vm}. In the companion verified HOLTrace
checker~\cite{fermat,holtrace}, the same s2n-bignum methodology
yields a fast machine-code proof checker rather than a kernel rule.

\subparagraph*{Execution inside proofs.}
In ACL2, verified guards license direct execution in Common
Lisp~\cite{guards}. Boespflug, D\'en\`es and Gr\'egoire compile
reduction in Coq to native code~\cite{native}, trusting the OCaml
compiler. Lean's \code{decide +native} trusts its compiler and records
an axiom for the result~\cite{lean}. In Isabelle/HOL, \code{code_reflect}
makes generated code available in ML, and a computation can produce a
checkable certificate or enter the logic through an
oracle~\cite{isacode}; \code{thm_oracles} reports oracle dependencies
of individual theorems~\cite{isar}. In all of these the translation
from logic to executable code is trusted. Here each bytecode translation
comes with a proof and the machine code with a theorem, so only the
monitor's compiler is trusted. Our audit covers the entire session.

\subparagraph*{Flyspeck.}
The original proof~\cite{fly,source} supplies the geometry, linear
programs, statement and reconstruction infrastructure. The Isabelle
developments of Bauer and Nipkow~\cite{afp,tame} give the historical
classification. Flyspeck in Candle~\cite{port} supplies the reflected
numerical algorithms and certificates, the monotonicity and pruning
proofs, and the graph step invariant. We port these arguments, change
how their computations are justified, and prove the connections needed
by the running HOL Light development. The comparisons of
\cref{tab:headline} therefore concern different systems doing related
work, not two matched end-to-end proofs.

\section{Conclusion and outlook}\label{sec:conclusion}

Proof by reflection need not stop at a verified evaluator. When the
executed bytes themselves carry a theorem, a small observation rule lets
an LCF kernel use native speed while keeping one theorem store and one
set of definitions. For Flyspeck this closed the seams between provers and
sessions and turned the 5,000 processor-hour nonlinear verification into
hours on one machine.

The remaining assumption is observational. Its scope could shrink in
several ways. The \ev{src/vm.S}{interpreter} has bounded arithmetic,
stack, arena and fuel, and the monitor can time out, but these limits
affect only which witnesses succeed. The proof on the right of
\cref{fig:rule} needs only $\acc(P)$. A verified evaluator such as
Candle's could prove the abstract run on a concrete witness and derive
$\acc(P)$ by existential introduction, at its own speed. A
\ev{native-compute-worker-note.md}{proposal} would instead extend the
verified HOLTrace checker~\cite{holtrace} with records for \run. To keep
that checker's derivability guarantee, a new machine proof would have to
show that each accepted record justifies a HOL derivation of $\acc(P)$.
Alternatively the checker could run the interpreter inside its own
verified execution. The monitor and operating system would then leave
the trusted base and only fidelity of the x86 model would remain, but
the guarantee would become truth in HOL's standard semantics rather than
derivability. Beyond Flyspeck, the same route applies to any large
certificate that a HOL function can check, from SAT and arithmetic
certificates to enumerations.

\section{Verification and availability}\label{sec:replay}

The \href{\repo/tree/\revision}{evidence revision \texttt{\pin}}
includes the theorem scripts, monitor, raw timing tables, selected
transcripts and compressed event logs. The \ev{scripts/setup.sh}{setup}
and \ev{scripts/fly.sh}{source scripts} pin HOL Light, s2n-bignum,
Flyspeck and the Candle port. With Git and Python 3.11 or later, the
following commands check the graph events against the job inventories
and reconstruct the linear programming totals without HOL Light.
The paper directory on the main branch adds \code{make -C paper check},
which regenerates all tables and headline figures from the stored
evidence.
\begin{lstlisting}[basicstyle=\ttfamily\footnotesize,columns=fullflexible,keepspaces=true]
git clone https://github.com/JUrban/hl-native-reflection.git
cd hl-native-reflection
git checkout --detach a8c9a11830eb25464c40df550053aa70f3d0e90e
python3 scripts/kepler_session.py results/kepler-events.log.gz \
  | diff -u results/kepler-session.json -
python3 scripts/kepler_lp.py results/kepler-lp.txt
\end{lstlisting}
Replaying the proofs needs a trusted Linux x86-64 host with 4\,KiB pages,
the integer features listed in the monitor, permission to trace a child,
OCaml 4.14.1 and the \ev{README.md}{documented build dependencies}.
After \code{make setup}, the targets \code{prove verify-pin check
test-altered} replay the main machine proof and the primitive's tests,
including the refused lookalike contract, and \code{make vm-proof}
proves the interpreter in stock HOL Light. The combined driver
\code{make kepler WORKERS=24} is intended to replay all stages in a
fresh process and needs many hours, memory and disk space. The joint
session ended with \code{NC_FINAL_OK 3 21725} and
\code{NC_KEPLER_OK 3 5735 15990}. Different successful retries can
change the audit digest. As of the evidence revision, a clean unattended
run through all four graph computations and the final inference remains
to be demonstrated.

\paragraph*{Acknowledgements and development.}
We thank the Flyspeck, HOL Light, s2n-bignum, CakeML and Candle
contributors. Josef Urban directed the project. Claude Opus 5.5 helped
draft the \ev{native-compute-worker-note.md}{initial proposal}, reviewed
the repository and revised the presentation of this paper. The coding
agent GPT-6.3 Astra at \code{xhigh} implemented the extension, developed
and adapted the proof scripts, ran the experiments and drafted this
paper, including the figures and table generator.

\bibliography{paper}
\end{document}

%% file: data.tex
\newcommand{\revision}{a8c9a11830eb25464c40df550053aa70f3d0e90e}
\newcommand{\pin}{a8c9a118}
\newcommand{\vmbytes}{987}
\newcommand{\runlines}{113}
\newcommand{\pinlines}{24}
\newcommand{\monitorlines}{175}
\newcommand{\arithrows}{%
64 & 0.097 & 10.06 & 2.27 & 9.22 \\
1,024 & 1.25 & 10.43 & 221.97 & 9.69 \\
16,384 & 19.27 & 16.81 & 13,658.66 & 18.74 \\
1,000,000 & 1,950.48 & 533.26 & timeout & 1,014.65 \\}
\newcommand{\boxrows}{%
\ev{results/a2.csv}{8,192} & 6,153.468 & 4.532 & 3.023 \\
\ev{results/a2-scale.csv}{262,144} & unmeasured & 4.764 & 79.643 \\}
\newcommand{\nltime}{8,251.35}
\newcommand{\nlhours}{2.3}
\newcommand{\nlordwall}{7,742.83}
\newcommand{\leafcount}{17,391,869}
\newcommand{\nlobs}{39,285.61}
\newcommand{\nlparent}{6,053.93}
\newcommand{\nlsumhours}{12.6}
\newcommand{\candlehours}{65.2}
\newcommand{\bigcount}{3,658}
\newcommand{\bigours}{62,030}
\newcommand{\bigcandle}{132,972}

\newcommand{\smallbefore}{1,777.2}
\newcommand{\smallafter}{573.1}
\newcommand{\allcalls}{21,725}
\newcommand{\graphhours}{113}
\newcommand{\graphwall}{8.4}
\newcommand{\graphrows}{%
3 & 11 & 0 & 31.38 & 85.75 \\
4 & 969 & 0 & 2,414.58 & 34,006.65 \\
5 & 10,645 & 0 & 19,237.60 & 251,708.30 \\
6 & 4,364 & 92 & 8,599.48 & 120,957.42 \\}
\newcommand{\auditrows}{%
Inequalities & 5,735 & 5,701 & 403,831,224 & 278,092,520 \\
Graphs & 15,990 & 15,990 & 1,206,443,456 & 0 \\}
\newcommand{\lprows}{%
\ev{results/kepler-lp.txt}{Joint} & 5,632.1 & 6,835.2 & 11,264.5 & 17,311.4 & 18,053.2 \\
\ev{results/kepler-replay.txt}{Replay} & 6,012.6 & 7,234.6 & 11,932.1 & 18,468.9 & 19,556.2 \\
\ev{results/kepler-lp-baseline.txt}{Control} & 6,406.2 & 11,966.2 & 19,464.8 & 26,401.0 & 26,842.2 \\}
\newcommand{\lphours}{5.0}
\newcommand{\lpcontrolhours}{7.5}
\newcommand{\lpgain}{1.5}
\newcommand{\weights}{31,986,091}